\ifdefined\pdftrailerid\pdftrailerid{}\fi
\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[english]{babel}
\usepackage{lmodern}
\usepackage[left=27mm,right=27mm,top=24mm,bottom=24mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[expansion=false]{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Grid-free hypersurfaces, column degree and the geometric Zarankiewicz threshold},pdfauthor={Bernardo Quintero}}
\newcommand{\printdoi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\FF}{\mathbb F}
\newcommand{\CC}{\mathbb C}

\newcommand{\ZZ}{\mathbb Z}
\newcommand{\PP}{\mathbb P}
\newcommand{\AAff}{\mathbb A}
\newcommand{\OO}{\mathcal O}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\cH}{\mathcal H}

\newcommand{\gr}{g^{\rm op}}
\newcommand{\ga}{g^{\rm aff}}

\title{\bfseries Grid-free hypersurfaces, column degree and the geometric Zarankiewicz threshold}
\author{Bernardo Quintero\\[-2pt]\small\href{https://orcid.org/0009-0001-4667-150X}{ORCID 0009-0001-4667-150X}}
\date{30 December 2026}
\begin{document}
\maketitle
\begin{abstract}
How much can a forbidden grid tell us about the degree of an algebraic incidence relation? Over the complex numbers we disprove Conjectures B, C and D of Bukh and Jiang, even for irreducible hypersurfaces. In the plane the obstruction already occurs when two rows have at most two common columns. With at most one common column, the birational conjecture holds and the two fixed-domain conjectures still fail. For the higher-dimensional question we consider hypersurfaces with an irreducible component dominating both factors. Among these, the least possible maximum number of common columns of $s$ distinct rows is $2^{s+o(s)}$, both on product opens and on the full affine product. The ratio to $2^s$ grows at least linearly. Our lower bound counts the initial monomials of sections on the coefficient image.
\end{abstract}

\section{Questions and results}

Two plane curves of large degree may meet in very few points. Can this happen for \emph{every} pair of curves in a two-parameter family, even after one is free to choose coordinates that make the curves as simple as possible? In our first example, two common points suffice. A general member is a double cover of a line and can have arbitrarily large genus.

Work over $\CC$ unless otherwise indicated, and take $s\ge2$. For nonempty Zariski opens $X,Y\subset\PP^s$ and a hypersurface $H\subset\PP^s\times\PP^s$, view $H\cap(X\times Y)$ as incidences between rows $x$ and columns $y$. Its \emph{width} is the supremum of the numbers of distinct common columns of $s$ distinct rows. Width less than $t$ is precisely $(s,t)$-grid-freeness. In the terminology of Bukh and Jiang \cite[\S\S1--2]{BJ}, $H$ is almost-$(s,t)$-grid-free if there is such a product of opens on which its width is less than $t$.

Conjectures B, C and D of Bukh and Jiang \cite[\S2, p.~5 of v2]{BJ} seek an equation
\[
                         F(x,\sigma(y))=0,\qquad \deg_y F\le d(s,t).
\]
In B one may shrink the product opens and use a Cremona transformation $\sigma$ of the column space. In C the opens are prescribed, the equation must hold throughout them, and $\sigma$ must be an isomorphism of $Y$ onto a subvariety of $\PP^s$. In D both parts are full affine spaces and $\sigma$ must be a polynomial automorphism. The equations in B and C are bihomogeneous. Equality is set-theoretic. We use projective closures for affine examples when discussing B or C. The first version of the conjectures \cite{BJ1,Jiang} imposed irreducibility. Our negative examples also address that version.

\begin{theorem}\label{plane}
In dimension two the following statements hold.
\begin{enumerate}
\item For every $t\ge3$, all three conjectures fail, even for irreducible input. One affine family of width two has exact minimum column degree $h+2$ for each integer $h\ge1$. In C there are also counterexamples with $Y=\PP^2$.
\item At $t=2$, B holds with $d=1$. Up to independent birational changes on the two sides, every nontrivial example is point-line incidence on product opens.
\item At $t=2$, C and D fail even for irreducible input on $\AAff^2\times\AAff^2$. C holds with $d=1$ if $Y=\PP^2$ or if there are only finitely many isolated columns. On the full affine product with no isolated vertices, independent polynomial automorphisms put the relation in the form $v=au+b$.
\end{enumerate}
\end{theorem}

Here a hypersurface is \emph{nontrivial} if it has an irreducible component dominating both factors. A one-sided component meeting the specified product would already give arbitrarily large grids, since $s\ge2$. One-sided components can thus be dropped throughout. An empty relation on an open product can be described by the constant $1$. Thus among positive upper bounds on width in the plane, only the bound one forces B. The projective-column assertion sharpens the bound $2$ in \cite[Theorem~4]{BJ}.

Let $\gr_s$ be the least width over all nontrivial hypersurfaces and product opens, and $\ga_s$ the corresponding least width on the full affine product. These quantities count \emph{geometric} columns, a condition stronger than counting just the points of a finite field.

\begin{theorem}\label{width}
One has $\gr_2=\ga_2=1$. For $s\ge3$,
\[
 \max\left\{(s-1)(s-2)+2,\ 2^{s-2}\left(1+\frac{s-1}{8}\right)\right\}
 \ \le\ \gr_s\ \le\ \ga_s\ \le\ 2^{s+O(\sqrt s)} .
\]
In particular $\lim_{s\to\infty}(\gr_s)^{1/s}=\lim_{s\to\infty}(\ga_s)^{1/s}=2$.
The upper bound is witnessed by an irreducible graph with integer coefficients, giving exactly $q^{s-1}$ neighbours per row and the same geometric upper bound over finite fields of all sufficiently large characteristics, for each fixed $s$. In dimension three an explicit equation on tori gives $\gr_3\le 5$.
\end{theorem}

\begin{theorem}\label{higher}
For every $s\ge2$, B fails whenever $t>2\gr_s$. All three conjectures fail on examples coming from irreducible affine hypersurfaces whenever $t>2\ga_s$. There is also an explicit bound $L_s=2^{s+O(\sqrt s)}$ in \eqref{eq:L} such that C and D fail on affine examples whenever $t>L_s$.
\end{theorem}

The proof of Theorem~\ref{higher} converts a nontrivial relation of finite width into one with unbounded genus along intersections of $s-1$ rows. This links the two problems. A bound on geometric width gives a range in which the conjectured degree bound fails. The intermediate widths in dimensions $s\ge3$ remain open.

\paragraph{Earlier constructions.}
Blagojevi\'c, Bukh and Karasev \cite[Proposition~1, Theorem~4 and Lemma~6]{BBK} constructed an integer hypersurface on the whole affine product with width less than $s^{4s}$ in \emph{both} orientations. They also gave the passage to sufficiently large positive characteristics. Our graph gives the base two for \emph{one prescribed orientation} and all geometric tuples.

Over a finite field it has $q^{s-1}$ neighbours per row. On $n=q^s$ vertices per side this gives the K\H{o}v\'ari--S\'os--Tur\'an power $n^{2-1/s}$ \cite{KST}. Polynomial graphs and selection of rows occur in Conlon \cite[Theorem~1.3 and \S3]{Conlon}. Random algebraic constructions, Hilbert function estimates and extra coordinates play a central role in Bukh \cite{B15,Bukh} and Chen, Liu, Yang and Ye \cite{CLYY}. The author's earlier result \cite[Theorem~1]{Q} gives base two for finite parts. Our construction here controls \emph{every} tuple over the algebraic closure. Conversely, our geometric lower bound does not apply when only rational common columns are counted.

Even the ground field can make a difference. For the sphere example after (1b) in \cite[p.~3 of v2]{BJ}, compare the complex obstruction in \cite{BBK}. Put $e=(1,\sqrt{-1},0)$ and $f=(0,0,1)$. The lines $ae$ and $f+be$ have squared distance one for all $a,b\in\CC$. Translating both lines by the same general vector makes them meet any two prescribed nonempty affine opens in infinitely many points each. The complex relation therefore contains grids of every size.

\paragraph{Plan of the paper.}
Section~2 gives the plane counterexamples. Section~3 explains the positive results through the projective image of the column coefficients. We use that image to prove lower bounds on width in Section~4. Sections~5 and~6 give a three-dimensional example and the general construction. Section~7 returns to the degree question via a branched cover. The appendix sharpens the exponential lower bound in Section~4 by a factor growing linearly with $s$.

\section{Three plane examples}\label{examples}

\paragraph{Degree after Cremona transformations.}
For $h\ge1$ use affine coordinates $x=(a,b)$ and $y=(u,v)$ and take
\begin{equation}\label{hyper}
                         v^2+u^{2h+2}=au+b .
\end{equation}
The total space is irreducible, as one can solve for $b$. Two distinct rows either have no common column or determine $u$, with at most two possible $v$'s. For a general row the polynomial $au+b-u^{2h+2}$ is square-free. The smooth projective model of that row is a double cover of the line branched at $2h+2$ points, hence has genus $h$.

Suppose a degree-$d$ representation in B exists. Restrict to product opens on which the column transformation is an isomorphism onto an open and the two relations agree. A general row is irreducible and meets the column open densely. Indeed the complement contains only finitely many irreducible curves as components and two rows cannot share a curve. The transformed row is therefore birational to a component of a plane curve of degree at most $d$. The equation on the row cannot vanish identically, since the original row is proper on the open. The plane genus bound gives
\[
                            h\le (d-1)(d-2)/2 .
\]
Here and below the genus of the smooth projective model is bounded by the arithmetic genus of a plane model \cite[Tag 0BYD]{Stacks}, \cite[Chapter~IV, Exercise~1.8]{Har}. Letting $h$ tend to infinity disproves B at every $t\ge3$. Any representation in C on the affine chart or in D gives one in B by restriction and homogenization, so these fail too.

The minimum plane degree of a hyperelliptic curve is classical. See Shin \cite[pp.~1--2 of the preprint]{Shin} and the references there to Coppens and Martens. In this family one coordinate change works simultaneously for all rows. In fact \eqref{hyper} has exact minimum column degree $h+2$ for all three changes on the affine example. Substitution $v=V+\sqrt{-1}\,u^{h+1}$ attains it. The lower bound for $h=1$ is the genus bound. For $h\ge2$ a birational plane system of degree at most $h+1$ would give a line bundle $L$ of this degree with at least three sections on the hyperelliptic normalization. By Riemann--Roch, $K-L$ has a nonzero section. Multiplication by it embeds the system into the canonical system, whose map factors through the double cover. Indeed the differentials $u^j\,du/v$ for $0\le j<h$ form a basis. This contradicts birationality.

\paragraph{Full projective columns.}
We use the shear of Bukh and Jiang \cite[Example~1, p.~4 of v2]{BJ}, this time retaining the full projective column space. On $\AAff^2\times\PP^2$, with columns $[T:u:v]$, take $D\ge2$ and
\[
                   T^{D-1}v+u^D=auT^{D-1}+bT^D .
\]
Two rows have at most one common affine column and precisely the one common point $[0:0:1]$ at infinity. Each projective row is irreducible of degree $D$, by dehomogenization and the absence of a factor $T$. The same argument with the parameter $b$ gives irreducibility of the total hypersurface. A biregular image of $\PP^2$ in itself is the whole plane by properness and dimension, and all its automorphisms are projective linear. Thus C cannot hold uniformly at $t\ge3$ even on this product.

\paragraph{The earlier reducible example.}
Remark~2 of \cite[p.~5]{BJ1} and Remark~4.2 of \cite[pp.~28--29]{Jiang} propose taking the union of the original and sheared incidences. The issue is the intersections between the two families. For row $i$ the curves in suitable affine charts are $v=L_i(u)$ and $v=L_i(u)-u^d$ with $L_i$ affine linear. Put $\Delta=L_2-L_1$. For a general pair of rows, $\Delta=0$ gives two distinct common columns, one from each same-family comparison. The crossed comparisons give $u^d=\Delta(u)$ and $u^d=-\Delta(u)$. For $d\ge2$ these add $2d$ distinct columns. Indeed a general $\Delta$ has a nonzero linear coefficient and constant term. Both polynomials have simple roots, a condition one can check by specializing $\Delta$ to a nonzero constant.

Nor can shrinking the opens remove the extra intersections. For a fixed affine column each choice of a family imposes one nontrivial linear equation on a row. Pairs meeting a given proper closed column boundary therefore form a set of dimension at most $1+1+1=3$ inside the four-dimensional row-pair space. Thus at least these $2d+2$ affine common columns survive for a general pair on any prescribed product of nonempty opens. The example \eqref{hyper} keeps the width at two by using a single double cover instead.
\begin{lemma}\label{chart}
Every isomorphism of $\AAff^s$ onto a locally closed subvariety of $\PP^s$ is a polynomial automorphism followed by a linear choice of affine chart.
\end{lemma}
\begin{proof}
The image is open by dimension. Its complement contains a divisor, for otherwise global regular functions would extend to $\PP^s$ by normality. Two different prime divisors in the boundary would give a nonconstant unit by dividing powers of their equations of the same degree. For a single deleted prime divisor of degree $d$, restriction gives class group $\ZZ/d\ZZ$ on the open, even with further deletions in codimension at least two \cite[II, \S6]{Har}. The affine class group is zero, so $d=1$. No additional closed subset can be missing inside this chart. Regular functions extend across it, and the inclusion between affine varieties would induce an isomorphism of coordinate rings.
\end{proof}

\paragraph{Width one in affine space.}
Take $D\ge1$ and
\begin{equation}\label{blow}
                             au+b u^D v=1 .
\end{equation}
A solution has $u\ne0$. The row conditions are linear in $(u,u^D v)$, and proportional distinct coefficient pairs give inconsistent equations. Hence the width is at most one. The equation is primitive linear in $a$, and on every row with $b\ne0$ it is primitive linear in $v$.
In inverse polynomial coordinates $(U,V)$ the transformed irreducible row has degree $D\deg U+\deg V\ge D+1$. Any equation with that zero set must be divisible by the transformed equation. Lemma~\ref{chart} gives the same conclusion for C after restricting to the image chart. This proves both negative statements at $t=2$. The entire line $u=0$ consists of isolated columns.

\section{The projective coefficient image}\label{coeff}

Related projective reductions appear in the author's work on graphs definable over finite fields \cite[Theorem~7.4]{Qdef} and \cite[proof of Proposition~3.2, ordinary degrees in \S3]{Qbar}. Here we work directly with the mixed equation on the original product of opens. We need an exact count on the prescribed column open, including its base points, under a width assumption in just one direction.

Retain the square-free mixed part of the bihomogeneous polynomial of a nontrivial finite-width relation. Write it as a decomposition of minimal length
\begin{equation}\label{decomp}
                      P(x,y)=\sum_{i=0}^N f_i(x)g_i(y).
\end{equation}
This is a rank factorization of its coefficient matrix. Each list is linearly independent, homogeneous of common positive degree on its own side, and has no common divisor. We use the rational maps
\[
 \alpha=[f_0:\cdots:f_N]\colon\PP^s\dashrightarrow(\PP^N)^*,
 \qquad \beta=[g_0:\cdots:g_N]\colon\PP^s\dashrightarrow\PP^N .
\]
Write $Z=\overline{\beta(\PP^s)}$. This is integral and nondegenerate. Let $B_Y$ be the base locus of the given $g_i$ in $Y$. Its points are adjacent to every row, so $B_Y$ is finite. We retain the base locus of the equations even when using a rational-map description.

\begin{lemma}\label{generic}
The map $\beta$ is generically finite of some degree $e$ onto its $s$-dimensional image closure. For $s$ general rows the number of common columns in $Y$ is exactly
\begin{equation}\label{eq:degree}
                             e\deg Z+|B_Y|.
\end{equation}
\end{lemma}
\begin{proof}
A general column has an $(s-1)$-dimensional family of neighbours in $X$ off the base locus of $\alpha$. This follows by dominance of each mixed component over both factors, after restriction to the dense opens. If a general fibre of $\beta$ were positive-dimensional, all its allowed points would have the same neighbours, contradicting finite width.
Thus $\dim Z=s$. In characteristic zero there is a dense smooth open $Z^\circ\subset Z$ over which $\beta$ on $Y\setminus B_Y$ is finite \'etale of degree $e$. Indeed one can first restrict the source to a suitable dense open, then exclude the image closure of its remaining lower-dimensional part.

Consider the incidence of a point $z\in Z$ and $s$ projective rows, with equations $f(x_j)\cdot z=0$. For every $z$ the row equation is nonzero by independence, so the incidence has dimension $s+s(s-1)=s^2$. Its projection to tuples is surjective by projective dimension, since at most $s$ hyperplanes cut $Z$. Over any fixed proper closed subset of $Z$ the incidence has smaller dimension. Thus a general tuple gives a nonempty finite intersection entirely in $Z^\circ$.

For general $z$ its row equation is geometrically reduced. Indeed over the column function field the square-free polynomial remains square-free by primitivity and localization, then geometrically so by characteristic zero. The generic equation over $\CC(Z)$ has this property after pullback, hence before pullback. Equivalently the repeated-factor loci in each fixed degree are closed. The incidence where at least one of the rows is singular on this fibre thus has dimension at most $s^2-1$, after accounting for the exceptional $z$ as above. At the remaining points over $Z^\circ$ the incidence is smooth by differentiation in the separate row variables. Generic smoothness for projection to row tuples now gives reduced zero-dimensional fibres. Therefore the hyperplanes meet $Z$ transversely at $\deg Z$ distinct points. Each has $e$ lifts in the specified column open, and the only additional columns are the base points.
\end{proof}

In particular $N-s+1\le\deg Z$ by nondegeneracy \cite[Theorem~0.1]{EGHP}. If $Y=\PP^s$ and there is no base column, the morphism pulls back a hyperplane to a hypersurface of degree $D=\deg g_i$. Intersecting $s$ of them yields $D^s=e\deg Z$, so $D\le(t-1)^{1/s}$ for a grid-free relation. The projective example of Section~\ref{examples} shows why a base column matters.

\subsection{The case of quadrilaterals}

\begin{proof}[Proof of the positive assertions of Theorem~\ref{plane}]
For $s=t=2$, Lemma~\ref{generic} gives $e=\deg Z=1$, $N=2$ and $B_Y=\varnothing$. Thus $\beta$ is a birational morphism on $Y$ to the plane, and it makes the relation linear in the column on suitable opens. The same argument applies to $\alpha$ by symmetry. The two maps give the asserted birational classification. Width one is attained by $v=au+b$. This proves the first statement of Theorem~\ref{width} as well.

For full projective columns we have just seen that $D=1$. More generally, a fibre of $\beta$ on $Y$ containing a nonisolated column has only one point. A nonempty row-neighbourhood is open in a projective hypersurface and has infinitely many points, and all columns in that fibre share it. Thus finitely many isolated columns imply that $\beta$ is quasi-finite. A quasi-finite separated birational morphism to a normal variety is an open immersion by Zariski's Main Theorem \cite[Tags 05K0 and 0AB1]{Stacks}. This proves C with the original row coordinates.

If the full affine relation has no isolated vertices, both maps are open immersions. By Lemma~\ref{chart} they identify the two affine planes with complements of lines in the projective plane and its dual. Write $L$ for the deleted column line and $p_0$ for the point whose pencil is the deleted dual line. If $p_0\notin L$ then $p_0$ would be an isolated column. Thus $p_0\in L$. Choose projective coordinates taking $L$ to infinity and $p_0$ to the vertical direction. The surviving rows are precisely the lines $v=au+b$, parametrized by the affine chart of the dual plane. Both changes on the original affine spaces are polynomial automorphisms.
\end{proof}

\subsection{Plane columns with distinct neighbourhoods}

Call the columns generically twin-free if no two distinct columns on some dense open have the same neighbours in $X$. Equivalently, $e=1$. Indeed on a dense open the row equations for a fixed column are reduced, and none of their components is supported in the deleted boundary, by the same primitivity and generic reducedness argument as in Lemma~\ref{generic}. Equality of neighbourhoods there is precisely proportionality of the equations, hence equality of $\beta$-images. This characterization works for any $s$.

\begin{proposition}\label{twins}
In dimension two, B holds for generically twin-free columns with $d\le 3(t-1)^4$.
\end{proposition}
\begin{proof}
The surface $Z$ is rational of degree at most $t-1$ by Lemma~\ref{generic}. By Schicho's bound on parametric degree \cite[Remark~7 and Theorem~20]{Schicho}, it has a birational parametrization by forms of degree at most $3(\deg Z)^4$. The transition from $\beta$ to this parametrization is a Cremona transformation of the column plane. Using the new forms in \eqref{decomp} proves the claim.
\end{proof}

\section{Two lower bounds on the width}

\subsection{An algebraic regularity bound}

Call a map $k$-regular if the images of any $k$ pairwise distinct inputs are linearly independent, using representatives for projective images. For the topological problem see Blagojevi\'c, Cohen, L\"uck and Ziegler \cite{BCLZ}. The following diagonal argument gives the necessary half of \cite[Conjecture~1.11]{BJJM} for holomorphic maps. It uses a dimension theorem for zero sets and leaves the continuous question open here.

\begin{lemma}\label{regular}
Let $U$ be an irreducible variety of dimension $m>0$ over an algebraically closed field. If $k\ge2$ and $U\to\PP^{R-1}$ is a $k$-regular morphism, then
\[
                                R\ge 1+(k-1)m .
\]
The same holds for holomorphic maps on a complex manifold of dimension $m$.
\end{lemma}
\begin{proof}
Work in a nonempty chart where representatives $p(x)$ have first coordinate one. Choose scalars $c_1,\ldots,c_k$ summing to zero with no nonempty proper subsum zero. Such choices avoid finitely many proper subspaces in the sum-zero hyperplane. On the product of $k$ copies of the chart consider
\[
                                \sum_{i=1}^k c_i p(x_i)=0 .
\]
Grouping the equal $x_i$ shows that the zero set is exactly the small diagonal, since independence holds also for shorter lists of distinct points. The first coordinate is automatic. The diagonal has codimension $(k-1)m$, and there are only $R-1$ equations. The height theorem gives the claim, also locally for holomorphic functions.
\end{proof}

There is a useful variant for maps into Grassmannians as in \cite{Grass}. Let $k\ge2$ and $a\ge1$, and take a morphism from $U$ to the Grassmannian of $a$-dimensional vector subspaces of an $R$-dimensional space. Suppose the images of any $k$ pairwise distinct inputs are in direct sum. Represent the spaces locally as graphs of $(R-a)\times a$ matrices $A(x)$. Off the small diagonal $\sum_i c_i A(x_i)$ has full column rank, by applying the preceding grouping argument to the graph vectors of any nonzero vector in its kernel. On the diagonal the matrix is zero. The maximal-minor height bound gives
\[
                      R\ge \max\{ka,\,(k-1)m+2a-1\}.
\]
Indeed the rank-deficient locus of such matrices has codimension $R-2a+1$, and its nonempty inverse image on a smooth chart has codimension at most this by intersecting with the graph of the matrix map.

\begin{proposition}\label{rank}
For a nontrivial relation of finite width and $s\ge3$,
\[
                 N\ge(s-1)^2+1,\qquad \deg Z\ge(s-1)(s-2)+2 .
\]
\end{proposition}
\begin{proof}
Choose a general allowed column with image $z\in Z^\circ$ as in Lemma~\ref{generic}. Its neighbouring rows off the base locus of $\alpha$ give a family of dimension $s-1$ in the row domain. Their coefficient vectors lie in the $N$-dimensional annihilator of $z$. Any $s$ of them are independent. Otherwise at most $s-1$ independent linear equations cut out their common locus in $Z$ through $z$. This would leave a positive-dimensional intersection meeting $Z^\circ$, hence infinitely many allowed common columns. Apply Lemma~\ref{regular} to an irreducible component of the family to get the first inequality.

Nondegeneracy gives $\deg Z\ge N-s+1\ge(s-1)(s-2)+1$. If the last bound were attained, $Z$ would be a variety of minimal degree with $N=(s-1)^2+1$. By the classification \cite[Theorem~0.1]{EGHP}, it would be swept out by planes. Indeed the codimension $(s-1)(s-2)$ is at least two, rational normal scrolls including cones have linear rulings of dimension $s-1$, and the Veronese surface and its cones have codimension three, which does not occur here.

Choose the general $z$ first and a plane in $Z$ through $z$. A neighbouring row hyperplane contains a line in this plane through $z$. Containment of that line imposes at most two equations on row parameters with a known solution in the allowed open. Since $s\ge3$ this gives infinitely many such rows. The line meets $Z^\circ$ in infinitely many points, giving the contradiction.
\end{proof}

\subsection{Local multiplicity}

We recall the local argument in \cite[Lemmas~4.1--4.2]{Qbar}. See also \cite[Proposition~13.1]{Qdef} for a related contact estimate. It will also locate a point where a linear section separates many jets.

\begin{lemma}\label{local}
Suppose $s$ hyperplanes isolate a smooth point $z$ of a projective $s$-fold $Z$. Let $a$ be the rank of their differentials on $T_z Z$. Then
\[
                       2^{s-a}\le \operatorname{length}_z
                       (Z\cap H_1\cap\cdots\cap H_s)\le\deg Z .
\]
\end{lemma}
\begin{proof}
In the completed regular local ring eliminate $a$ equations with independent linear parts and subtract their span from the others. In $j=s-a$ variables the remaining ideal $I$ is generated by $j$ series in the square of the maximal ideal $\mathfrak m$. Write $\lambda$ for the length of the quotient. For $j>0$, filtering by powers of $I$ gives
\[
 \binom{2n+j-1}{j}
 =\operatorname{length}(R/\mathfrak m^{2n})
 \le\operatorname{length}(R/I^n)
 \le \lambda\binom{n+j-1}{j}.
\]
Indeed the graded pieces are generated over $R/I$ by the monomials of the corresponding degree in $j$ generators. Let $n$ tend to infinity. For $j=0$ the length is one.

For the upper bound one may successively intersect with the hyperplanes, discarding components missing $z$. Locally at $z$ the equations are a system of parameters in a regular local ring, hence a regular sequence. Each prefix therefore has the expected codimension there, and no next hyperplane contains a component retained through $z$. The cycles of these proper sections near $z$ are the fundamental cycles of the scheme sections, since each local prefix is Cohen--Macaulay \cite[\S\S2.3, 7.1]{Fulton}. In particular the final coefficient is the local length. At each step the sum of degrees with multiplicity cannot increase, which proves the bound even in the presence of excess components elsewhere.
\end{proof}

\begin{proposition}\label{exp}
For the coefficient image of any nontrivial relation of finite width, $\deg Z\ge2^{s-2}$.
\end{proposition}
\begin{proof}
Choose $z$ and an allowed neighbouring row as in Proposition~\ref{rank}, also for $s=2$. In $T_z^* Z$ fix a two-dimensional subspace containing that row's differential, taking a local trivialization for the hyperplane sections. Requiring a row to pass through $z$ and its differential to lie in this subspace imposes at most $1+(s-2)$ equations on $x$. Their common locus through the chosen row has positive dimension.
Choose $s$ distinct allowed rows in it. Their hyperplanes isolate $z$ on $Z$, because a positive-dimensional component through $z$ would meet $Z^\circ$ in infinitely many points. Apply Lemma~\ref{local} with $a\le2$.
\end{proof}

Together with \eqref{eq:degree}, this proves the quadratic bound of Theorem~\ref{width} and already gives the correct exponential base. Theorem~\ref{th:vol} in the appendix supplies the additional linear factor. In particular there is no nontrivial almost-$(s,s)$-grid-free hypersurface for $s\ge3$.

\section{A three-dimensional example}\label{torus}

\begin{proposition}\label{three}
On two copies of $(\CC^\times)^3$ the equation
\begin{equation}\label{product}
                        \prod_{i=1}^3(1+x_i y_i)=1
\end{equation}
has width five in both orientations. Thus $4\le\gr_3\le5$, and B fails for $s=3$ and $t\ge11$.
\end{proposition}
\begin{proof}
The relation is symmetric. It is irreducible, as $z_i=1+x_i y_i$ identifies it with the product of the row torus and the open $z_1z_2z_3=1$, $z_i\ne1$. Suppose three distinct rows contain a common integral curve of columns. On its smooth projective model let $I$ index the nonconstant $y_i$. For $i\in I$, write $E_i$ for the pole divisor of $y_i$, $e_i=\deg E_i>0$, and $F_i(a)$ for the zero divisor of $1+a y_i$, $a\ne0$. Each $F_i(a)$ has degree $e_i$, is disjoint from $E_i$, and is disjoint from $F_i(b)$ for $b\ne a$. The row identities force
\begin{equation}\label{div}
                  \sum_{i\in I} F_i(x_i)=D_0:=\sum_{i\in I}E_i .
\end{equation}
One varying coordinate is impossible. With two, each $F_i(x_i)$ is bounded by the other pole divisor, so their degrees coincide and each is the other pole divisor. This determines both active coefficients, and then the remaining one by \eqref{product} since the constant column coordinate is nonzero.

Now let $|I|=3$. Distinct rows cannot agree in two slots by \eqref{product}. If all three agree in one slot, subtract its divisor in \eqref{div}. In the larger-degree remaining slot, three disjoint fibres of that degree must fit inside a divisor of at most twice that degree. Thus each slot uses at least two values. Two disjoint fibres and the pole divisor for slot $i$ are all contained disjointly in $D_0$, whence $3e_i\le\deg D_0$. Summing gives equality throughout. Each slot has exactly two values, with
\[
                       F_i(a)+F_i(b)=D_0-E_i .
\]
In particular the three pole divisors are pairwise disjoint. Some two rows agree in one slot. In the remaining slots $j,k$ both entries differ, and \eqref{div} gives $F_j(a)+F_k(c)=F_j(b)+F_k(d)$. The two fibres within each slot are disjoint, so they swap across slots. This forces $D_0-E_j=D_0-E_k$, impossible. This proves finiteness.

Compactify the columns in $(\PP^1)^3$ in the Segre embedding of degree six, as is seen from its Hilbert function $(n+1)^3$. Each row is a hyperplane section. Successive cuts have total component degree at most six, including any components retained whole. All common torus points are isolated, and the affine origin is a common point outside the torus, accounting for at least one further component. Thus there are at most five common torus points.

For equality, the seven nonconstant square-free monomials in $y$ in \eqref{product}, homogenized separately in each variable, have just the origin as common base point on $(\PP^1)^3$. At every other boundary point the condition on a row is nonzero. Hence the triple incidence over that part has dimension at most $2+3\cdot2<9$. A general triple avoids it, meets transversely at the origin by the matrix of the three rows, and has reduced torus intersection by generic smoothness as in Lemma~\ref{generic}. Proper intersection therefore leaves five points on the torus. Apply Theorem~\ref{higher} for the last assertion.
\end{proof}

\section{A finite-width graph on all of affine space}\label{graph}

We want a graph with no exceptional tuple of distinct rows, including tuples outside any preselected finite set. The count of row tuples costs $s^2$ dimensions. We can afford this cost by first controlling the common cone of the leading quadratics and then cutting the remaining components with auxiliary equations. The key is to impose the auxiliary equations in the reverse of the order in which they define their coordinates.

The leading-cone restriction and the weighted degree count are related to \cite[Section~2]{Q} and \cite[Proposition~9.1]{Qbar}. The construction below gives an irreducible graph on the full affine product with a bound for all geometric tuples in one orientation. Throughout, a general choice means one in a nonempty Zariski open of the finite-dimensional coefficient space.

Fix $s\ge2$, $D\ge4$ and put $B=s-1$, $T=s^2+2$. Define
\begin{align*}
 u&=\min\{h\ge1:B\tbinom h2+h^2\ge T\},&
 v&=\min\{h\ge1:\tbinom{h+D}D\ge T\},\\
 w&=u-1+v,&
 \delta_i&=\min\{j\ge1:\tbinom{i+j}i\ge T\}\qquad(1\le i\le w).
\end{align*}
The column is $(y,\xi)\in\AAff^B\times\AAff^1$. Introduce auxiliary coordinates
\[
                 e_i=f_i(y,e_1,\ldots,e_{i-1}),\quad 1\le i\le w,
\]
where $f_i$ has arbitrary nonconstant monomials of degree at most $\delta_i$ and no constant. This determines $e=e(y)$ polynomially with $e(0)=0$. Let $\cH$ be spanned by the nonconstant monomials through degree two in $(y,e)$ and those through degree $D$ in $e$ alone. Choose $G-1$ in the tensor product of the polynomials through degree $s-1$ in $x\in\AAff^s$ with $\cH$.

\begin{theorem}\label{upper}
For a general choice of the coefficients the graph
\begin{equation}\label{graphdef}
                  \xi=G(x;y,e(y)),\qquad G(x;0,0)=1
\end{equation}
has width at most
\begin{equation}\label{eq:L}
           L_s(D)=\left\lfloor 2^B(D/2)^w\prod_{i=1}^w\delta_i\right\rfloor,
           \qquad L_s=L_s(5).
\end{equation}
\end{theorem}

\subsection{Counting exceptional systems}

We use dimension estimates for systems of polynomials. Along a list of cuts ending at a specified irreducible component, trace back a chain of containing components of the prefixes. A step either drops dimension by one or retains the preceding component. In the latter case the new polynomial vanishes on that entire component. If its fresh coefficients have restriction rank at least $r$ there, retention costs at least $r$ dimensions, even with previously fixed terms.

More precisely, at a geometric generic point of an exceptional stratum one can adjoin auxiliary choices such as the linear span of the last component, and then the coefficient lists successively. Each preceding component is defined over an algebraic extension of the field generated up to that point. At a retention the linear equations therefore lower the possible increase of transcendence degree by the stated rank. One subtracts the dimension of any preliminary choices from the total deficits. This argument only needs the bad locus itself to be constructible. Fibre dimension and images in our finite type parameter spaces have the needed constructibility \cite[Tags 05F6, 05F9 and 054K]{Stacks}.

The following estimate also follows from Tseng's bounds \cite[Definition~3.9, Lemmas~4.2--4.3 and Theorem~4.4]{Tseng} by taking $r=B-1$, $k=B$, $a=u$ and all degrees two, in the nonempty case. Here is a direct proof for quadratics.

\begin{lemma}\label{cone}
In the space of $B$ homogeneous quadratics in $B$ variables, systems whose common cone has dimension at least $u$ have codimension at least $T$.
\end{lemma}
\begin{proof}
If $u>B$ the locus is empty. Otherwise let $C$ be a component of dimension at least $u$ with linear span $W$ of dimension $j$. Restrict to $W$. The component is still maximal, and every ancestor in a chain leading to $C$ spans $W$ and has dimension at least $u$. At least $B-j+u$ steps retain a component.

The restriction rank of homogeneous quadratics on each such ancestor is at least $j(u+1)/2$. Choose $j$ independent points on the cone as a basis. Vanishing imposes all $j$ diagonal equations. At each basis point, differentiating on the tangent space modulo the radial direction gives at least $u-1$ further independent conditions on the off-diagonal coefficients involving that coordinate. Echelon reduce each set in the same column order. Each possible pivot column belongs to at most two sets. Keeping one row per distinct pivot gives at least $j(u-1)/2$ independent rows.

The span $W$ uses at most $j(B-j)$ parameters. The net codimension is at least
\[
             (B-j+u)j(u+1)/2-j(B-j)
             \ \ge\ B\tbinom u2+u^2\ \ge\ T.
\]
The first expression is concave in $j$ on $[u,B]$, with its smaller endpoint value at $u$.
\end{proof}

\subsection{Proof of Theorem~\ref{upper}}

Fix $s$ distinct rows. Evaluation of row polynomials of degree at most $s-1$ on them is surjective. For each row take a product of $s-1$ affine linear forms separating it from the others. Eliminate $\xi$ by subtracting the first graph equation from the remaining ones. We obtain $B$ equations on $(y,e)$, called the main equations, with arbitrary independent coefficients in $\cH$ by linear surjectivity. The $f_i$ remain independent of these choices. Split $\cH$ as the direct sum of three monomial spaces. The first consists of homogeneous quadratics in $y$, the second of the linear terms in $y$ and the products $y_j e_i$, and the third of pure $e$ monomials of degrees $1$ through $D$. Expose the first two blocks for all $B$ equations, then the third block one equation at a time. Only after these exposures do we choose the $f_i$.

\paragraph{Main equations.}
Write $Q_l$ for the leading $y$-quadratic in the $l$th main equation $H_l$. Outside a locus of codimension at least $T$, Lemma~\ref{cone} bounds the dimension of their common cone by $u-1$. The first $j$ quadratics have common dimension at most $B-j+u-1$, since every component contains zero and the remaining cuts lower its dimension by at most $B-j$. For any fixed $e_0$, the equations $H_l(y,e_0)=0$ for $l\le j$ obey the same bound in $y$. Homogenize each equation to degree two, even if $Q_l=0$. Any positive-dimensional affine component has a projective closure meeting infinity in dimension one less, inside the projectivization of the common cone of the $Q_l$. At $j=0$ the assertion follows from $\dim\AAff^B=B$.

Each component of the affine prefix in $(y,e)$ has dimension at least $B+w-j$ by height, hence projects onto a subset of the $e$-space of dimension at least $w-u+1=v$. Before the next main equation there are therefore $v$ algebraically independent $e$-coordinates on each such component. The fresh pure $e$ coefficients have restriction rank at least $\binom{v+D}D-1\ge T-1$, allowing for the omitted constant. Consequently any retention costs at least $T-1$ dimensions.

\paragraph{Triangular equations.}
Now impose $e_i=f_i$ in the order $i=w,w-1,\ldots,1$. Immediately before step $i$ the equations already imposed express $e_{i+1},\ldots,e_w$ polynomially in $(y,e_1,\ldots,e_i)$ by forward substitution. Projection to those remaining coordinates is an isomorphism onto a closed subset. Each component has dimension at least $i$.

Let $E$ be an algebraic closure of the field generated by the choices already made, and take a preceding component over $E$. Retaining it means that $e_i=f_i$ holds identically on it. This is an affine linear system over $E$ in the fresh coefficients. If it is consistent over a larger field, it is consistent over $E$, as one sees by taking an $E$-basis of the span of the finitely many functions involved. Use one such solution to recover $e_i$ after dropping that coordinate. This projection is therefore an isomorphism onto its closed image. At least $i$ of the arguments of $f_i$ are algebraically independent on the component, so retention costs at least $\binom{i+\delta_i}i-1\ge T-1$ dimensions. Inconsistency leaves no retention to count.

With no retention, the $B+w$ equations in $B+w$ variables have only finitely many solutions. Thus positive-dimensional intersection has codimension at least $T-1$ for the fixed tuple, including the leading-cone exception. Allowing the rows to vary costs $s^2<T-1$. The closure of the bad image in the full coefficient space is proper, as required.

\paragraph{Counting columns.}
Replace each $y$-coordinate by a $D$th power plus a constant and each $e$-coordinate by a square plus a constant. The constants can be chosen to avoid the respective coordinates of the finitely many solutions. Each solution then has $D^B2^w$ distinct lifts. The main equations have degree at most $2D$, and the triangular ones at most $D\delta_i$. Each original equation vanishes at the origin since every constant term was omitted. None can vanish identically in a system with finite zero set, by the height theorem. The power substitutions are surjective over the algebraic closure and hence preserve nonconstancy.
Affine B\'ezout \cite[Theorem~1.1]{LR} bounds the original count by
\[
                      \frac{(2D)^B\prod_i(D\delta_i)}{D^B 2^w}.
\]
The coordinate $\xi$ is uniquely determined. This proves Theorem~\ref{upper}. \hfill$\square$

\paragraph{Size and reduction.}
For $D=5$ we have $u=\sqrt{2s}+O(1)$, $v=O(s^{2/5})$. Once $i\ge v$ we have $\delta_i\le 5$. For $i\ge\lceil(720T)^{1/6}\rceil$ we have $\delta_i\le6$, and always $\delta_i<T$. Hence
\begin{equation}\label{cost}
              \log_2 L_s\le s-1+\sqrt{2s}\log_2(25/2)+O(s^{2/5}).
\end{equation}
The graph equation is irreducible and depends on $x$ since otherwise the width would be infinite. Integral coefficient choices exist by Zariski density of the integer lattice. For a fixed such choice, existence of $s$ distinct rows with $L_s+1$ distinct common columns is constructible over $\operatorname{Spec}\ZZ$. It fails at the geometric generic point and therefore outside finitely many primes. Over $\FF_q$, choosing $y$ freely gives exactly $q^{s-1}$ columns at each row. This concludes Theorem~\ref{width}.

\paragraph{Why so many auxiliary variables?}
Suppose more generally that $w$ graph equations, fixed on the column side independently of the row, introduce auxiliary coordinates on $\AAff^s$, and fixing these makes the row equation quadratic or lower in the original column coordinates. Consider any incident pair in the allowed opens. After fixing the auxiliary coordinates there, the first row contains a flat of dimension at least $\lfloor(s-1)/2\rfloor$ through the point. Indeed kill the linear term after translation and take a totally isotropic subspace of the residual quadratic form. If $w+1$ is no larger than this dimension, take a $(w+1)$-flat there.
Vanishing identically on this flat imposes at most $\binom{w+3}{2}$ conditions on row parameters, with one known solution. If this is less than $s$, infinitely many allowed rows contain the flat. The $w$ graph equations still leave a positive-dimensional intersection on it through the point, a contradiction. Thus $w\ge\sqrt{2s}-O(1)$ in this framework. This observation concerns the number of auxiliaries. It does not give a corresponding secondary term for the actual width.

\section{Unbounded degree in every dimension}

\subsection{Covers of a curve cut out by rows}

We prove the first two assertions of Theorem~\ref{higher} together. Begin with a nontrivial finite-width relation of width $g$. Choose one irreducible mixed component, which cannot increase the width, and work in affine charts, taking the full affine product when that was the hypothesis. A finite change of column space of degree two will preserve an upper bound of $2g$ while forcing unbounded genus.

For an $(s-1)$-tuple of general rows the common column set off the coefficient base is nonempty and pure one-dimensional on the allowed open. Nonemptiness follows by adding one more general row and applying Lemma~\ref{generic}. For the upper dimension bound, count incidence over the column space off the base. It has dimension at most
\[
                            s+(s-1)^2=s(s-1)+1,
\]
whereas the tuple space has dimension $s(s-1)$. Height gives the complementary lower bound on each component. Moreover, for any fixed proper closed subset of the column space the same argument lowers the upper bound by one. Thus a generic fibre has at most finitely many points in that subset off the base.

Choose an integral curve component $C$ of the geometric generic fibre off the base. Use affine linear coordinates $(u,w)$ on the column space, with $u=(u_1,\ldots,u_{s-1})$, such that $u_1$ is nonconstant on $C$. For an arbitrarily large integer $M$ take the finite free morphism
\begin{equation}\label{cover}
                 \pi(u,v)=(u,w=v^2+a u_1^M+b).
\end{equation}
Use the preimage of the column open. Since there are at most two lifts of any column, the pullback relation has width at most $2g$.

On the smooth projective normalization of the closure of $C$, the rational function $h=w-a u_1^M$ has degree at least $M$ for general $a$. At a pole of $u_1$ the required pole order can be lost for at most one scalar $a$. For general $b$ the fibre $h=b$ has $\deg h$ distinct points, all over the smooth affine part under consideration. Thus $v^2=h-b$ gives an integral cover with at least $M$ simple branch points. Its normalized projective genus is at least $(M-2)/2$ by Riemann--Hurwitz.

The total pullback can also be taken integral. The projection of the original integral affine hypersurface to the columns is dominant and smooth on a dense open of the source in characteristic zero. Its smooth image contains an open. For fixed $a$ all but finitely many graphs $w=a u_1^M+b$ meet this open. At a smooth preimage the branch equation then has order one along a divisor, so it cannot be a square in the function field of the original hypersurface. The monic quadratic extension is free over its coordinate ring and embeds into the corresponding field extension. This proves integrality.

Now suppose a column representation in B of degree at most $d$ exists for the pullback. Restrict to opens on which the column map is an isomorphism and the equations agree. Under the finite map $\pi$, the excluded affine columns have image in a proper closed subset of the original column space. The dimension estimate above shows that the lifted curve meets the agreement open densely.

For precision about genericity, start with a finitely generated field of definition and an independent generic tuple, and take $C$ over the algebraic closure of its function field. Coordinates and $a,b$ can be chosen over the infinite field of definition, since the conditions above avoid proper closed sets. After a proposed representation is given, transport the reference tuple to one algebraically independent also over the new coefficients, extending the field embedding to the algebraic closure. The pole and branch properties persist. This justifies applying the excluded-set estimate even though the proposed change of variables may depend on our construction.

The curve maps birationally to a component of the intersection of $s-1$ equations of degree at most $d$ in $\PP^s$. It is a component since the intersection has local dimension one on the common open. Successive B\'ezout bounds its degree by $d^{s-1}$, allowing excess components elsewhere by keeping the proper sections along its generic point. For $s=2$ the curve is already plane. For $s\ge3$ a general linear projection from a projective $(s-3)$-plane to the plane is birational onto its image and does not increase degree. Indeed for each distinct pair the condition that their line meet the centre has codimension two in the Grassmannian, so a general projection identifies at most finitely many pairs, and is separable. The plane genus inequality yields
\[
                    M-2\le (d^{s-1}-1)(d^{s-1}-2).
\]
This precludes a uniform $d$ at any $t>2g$. It proves the first two assertions, since in the full affine case \eqref{cover} uses the entire new column space.

\subsection{Keeping the width for C and D}

In \eqref{graphdef} write the columns as $(u,W)$ with $u=y_1$ and $W=(y_2,\ldots,y_B,\xi)$. Write $P_0=G(x;y,e(y))-\xi$. Then $P_0(x;0,0)=1$, and $P_0$ depends on $W$. For arbitrarily large $m$ take
\[
                               P_0(x;u,u^m V)=0 .
\]
There are no solutions at $u=0$, and elsewhere the column substitution is injective. Thus the width remains at most $L_s$. The polynomial is irreducible by localization at $u$, since the substitution becomes an isomorphism and the polynomial has no factor $u$.

For any polynomial automorphism with inverse coordinates $(U,V')$, the transformed polynomial is of the form
\[
                        P_0(x;U,0)+U^m Q(x;U,V'),\qquad Q\ne0 .
\]
Nonvanishing follows by injectivity of both substitutions. If $m>\deg_u P_0(x;u,0)$, the second summand has column degree at least $m\deg U\ge m$, strictly larger than the first.
Every representing polynomial on the full product is divisible by this irreducible polynomial. This contradicts any fixed degree bound in D and, by Lemma~\ref{chart}, in C. Theorem~\ref{higher} follows.

\section{Further questions}

How fast must the ratio $\gr_s/2^s$ grow? Theorem~\ref{width} places its logarithm between $\log s-O(1)$ and $O(\sqrt s)$. Is the ratio bounded by a polynomial in $s$? Do we have $\gr_s=\ga_s$? Is $\gr_3$ four or five?

A separate issue is what remains of the degree question for coefficient maps with no multiple generic fibres. If $\beta$ is birational onto $Z$, a bounded-degree birational parametrization of $Z$ yields a positive answer to B for that relation, since the transition between the two parametrizations is Cremona. The double cover in \eqref{cover} deliberately introduces multiple fibres. In the plane at width one, the distinction between B and the fixed-open versions comes instead from exceptional fibres over isolated columns.

\appendix
\section{A linear factor in the width}\label{sec:volume}

The local intersection in Proposition~\ref{exp} already accounts for a factor of two per variable after two cuts. To see why more is needed, compare the number of independent linear coordinates left on the cut with the dimension of its quadratic jets. Many linear sections must vanish to order at least three. We shall count how much extra degree their products force.

\begin{theorem}\label{th:vol}
For $s\ge3$, the coefficient image of every nontrivial relation of finite width over $\CC$ satisfies
\[
                  \deg Z\ \ge\ 2^{s-2}\left(1+\frac{s-1}{8}\right).
\]
\end{theorem}

\subsection{The cut and its sections}
Write $\mathbb T_z$ for an embedded projective tangent space. At a general point $z$ of $Z$, the $s$ row hyperplanes chosen in Proposition~\ref{exp} cut out $z$ locally on $Z$. On $\mathbb T_z Z$ they impose at most two independent equations, by the condition on their differentials. Consequently $\dim_z(Z\cap\mathbb T_z Z)\le2$.

Let $M$ be a general section of $Z$ by two hyperplanes and take a general point $z$ on $M$. Put $n=s-2$ and $L=\OO_M(1)$. We may assume that the two successive sections are integral, $M$ is smooth at $z$, and
\begin{equation}\label{eq:cut}
   \deg M=\deg Z,\qquad \dim_z(M\cap\mathbb T_z M)=0,\qquad
   h^0(M,L)\ge (s-1)^2.
\end{equation}

At each step the variety to be cut has dimension at least two, since $s\ge3$. Bertini gives irreducibility for a general hyperplane section. For reducedness, the universal hyperplane incidence is integral, so its generic fibre is reduced and, in characteristic zero, geometrically reduced. Both properties hold on a dense open \cite[Tags 0G4C and 0578]{Stacks}. To see the local assertion, consider the irreducible incidence of a smooth point of $Z$ and two hyperplanes through it. Over a general point of $Z$, two general such hyperplanes cut transversely and isolate the point in $Z\cap\mathbb T_z Z$. Transversality is open, and isolation is open at the marked point by upper semicontinuity of local fibre dimension for the family of tangent sections. The tangent space to the cut is the cut of the tangent space, so the same assertion holds for general hyperplanes and a general point on their section. Finally a hyperplane cut of an integral projective variety loses at most one linear section, by the restriction sequence and constancy of global functions. Thus $h^0(M,L)\ge N-1$, and Proposition~\ref{rank} applies.

\paragraph{Initial forms near degree two.}
For any fixed rational $0<t<2$ and sufficiently large divisible $m$, every nonzero form of degree $mt$ in regular parameters at $z$ occurs as the lowest homogeneous part of a section of $mL$. Here we use additive notation for line bundles. We give the argument to specify the degree range and the smoothness required. Compare \cite[\S2]{MS}.

Blow up $z$ by $\pi:\widetilde M\to M$, with exceptional divisor $E$. The divisor $\pi^*L-2E$ is nef. For any integral curve through $z$, a hyperplane containing $\mathbb T_z M$ can be chosen to miss the generic point of the curve by \eqref{eq:cut}. The section vanishes to order at least two at $z$, so after subtracting $2E$ we have an effective divisor missing the generic point of the strict transform. On $E$ the restriction is $\OO_E(2)$, and curves disjoint from $E$ give no further condition.

Now $\pi^*L-tE$ is ample for small positive $t$, hence for $0<t<2$ by convexity with the nef endpoint. Write $\ell=mt$. Serre vanishing with the fixed twist $-E$ gives a surjection
\[
 H^0(\widetilde M,m\pi^*L-\ell E)\longrightarrow H^0(E,\OO_E(\ell)).
\]
Since $z$ is smooth, this is the map from sections vanishing to order at least $\ell$ to their forms of degree $\ell$, after a local trivialization. The same argument works for curves, where $E$ is a point. We will take a limit from below and need no assertion at $t=2$.

\paragraph{The initial monomials of linear sections.}
Trivialize $L$ by a nonvanishing coordinate. On a smooth open set take $n$ affine coordinates defining an \'etale map, and centre them at each point $p$ to obtain parameters $u=(u_1,\ldots,u_n)$. For a nonzero section write $\nu$ for the exponent of the lexicographically largest monomial of its lowest homogeneous part, with $u_1>\cdots>u_n$. This rule is additive on products. At a general point and after a general linear change of parameters the set $I$ of these exponents for $H^0(M,L)$ has $h^0(M,L)$ elements and satisfies
\begin{equation}\label{eq:piv}
 a\in I,\quad a_j>0
 \quad\Longrightarrow\quad
 a-e_j\in I,\qquad a-e_j+e_i\in I\quad (i<j),
\end{equation}
where $e_j$ is the $j$th unit vector. We include the two differentiation arguments since they give different parts of \eqref{eq:piv}.

At one smooth point some finite jet map on $H^0(M,L)$ is injective, since the filtration by order has zero intersection and the space is finite-dimensional. On a dense open the same jet order works. Write the jet matrix of a basis in increasing degree and, within each degree, decreasing lexicographic order. Its pivots are exactly $I$. The entries are regular in the point and the change of parameters on a suitable open set. Indeed the Taylor coefficients are obtained by the commuting coordinate derivations on the \'etale chart, divided by factorials. Thus, on a smaller dense open in this product, the pivots are constant and the reduced rows vary regularly.

Fix the change of parameters and move $p$ on the fixed variety $M$. For a pivot $a$ of degree $d$ take its reduced row
\[
 F(p,u)=\sum_\alpha c_\alpha(p) f_\alpha(p+u)
\]
with $f_\alpha$ the local functions of the basis. Here $p+u$ denotes formal translation in the chart. Differentiating at fixed $u$ gives
\[
 \sum_\alpha (\partial_j c_\alpha)(p) f_\alpha(p+u)
     =\partial_{p_j}F(p,u)-\partial_{u_j}F(p,u).
\]
The first term on the right has order at least $d$. If $a_j>0$ the second has leading monomial $a_j u^{a-e_j}$. The left side is a section with fixed coefficients at $p$, proving the first assertion.

For the other assertion fix $p$. In the space of degree-$d$ initial forms, apply the shear $g(\lambda):u_j\mapsto u_j+\lambda u_i$, $i<j$. If $f(\lambda)$ is the reduced row with pivot $a$ in this moving space, differentiating $g(\lambda)^{-1}f(\lambda)$ at zero shows that
$f'(0)-u_i\partial_j f(0)$ belongs to the original space. The first term contains only smaller monomials than $u^a$, while the second leads with $a_j u^{a-e_j+e_i}$. This proves \eqref{eq:piv}.

\paragraph{From products to volume.}
Write $\Delta_n=\operatorname{conv}(0,e_1,\ldots,e_n)$ and put
\[
 A=\{a\in I:|a|\ge3\},\qquad P=\operatorname{conv}(2\Delta_n\cup A),
 \qquad |a|=\sum_i a_i.
\]
We claim that
\begin{equation}\label{eq:vols}
  |A|\ge (s-1)^2-\binom{n+2}{2}=\frac{n(n+1)}2,\qquad
  n!\operatorname{vol}_n P\le \deg Z.
\end{equation}
The first estimate counts pivots using \eqref{eq:cut}. For the second, fix a rational $1<t<2$ and replace $2$ in $P$ by $t$ to obtain $P(t)$. This polytope is the convex hull of finitely many normalized exponents $a_j/m_j$ of sections of $m_jL$. The jet argument gives $t e_i$, and we can include $0,e_i$ in degree one using the affine coordinates.

Let $C=\sum_j |a_j|$. For an integer $l>C$ write any lattice point $v\in(l-C)P(t)$ as $\sum_j\lambda_j a_j$ with $\lambda_j\ge0$, $\sum_j\lambda_j m_j=l-C$. Rounding each $\lambda_j$ down leaves a nonnegative integer remainder vector of total degree at most $C$. Supply that vector with the degree-one coordinate sections, and fill the unused degree with the section of exponent zero. This realizes $v$ in $lL$. Distinct initial exponents give linearly independent products. Counting lattice points and comparing with the Hilbert polynomial gives
\[
  \operatorname{vol}_n P(t)\,l^n+O_t(l^{n-1})
       \le h^0(M,lL)=\frac{\deg Z}{n!}l^n+O(l^{n-1}).
\]
First let $l$ tend to infinity, then let $t$ increase to two.

\subsection{Counting the extra volume}
Here is the combinatorial part of the argument. The estimate uses both rules in \eqref{eq:piv}. Replacing a factor by an earlier one produces simplices inside $P$. Deleting factors lets us control the number of their possible translates by projections.

\begin{lemma}\label{lem:convex}
Let $I\subset\mathbb Z_{\ge0}^n$ be finite and satisfy \eqref{eq:piv}, with $n\ge1$. Define $A,P$ as above. Then
\[
                     \frac{n!\operatorname{vol}_n P}{2^n}
                  \ge 1+\frac{|A|}{4n}.
\]
\end{lemma}

\begin{proof}
We first give two estimates for a polytope $W\subset\mathbb R_{\ge0}^k$ containing zero and closed under coordinatewise decrease within the orthant. Assume it is the convex hull of lattice points. Write
\[
 u_0=1,\qquad u_i=i!\max_{|J|=i}\operatorname{vol}_i(\operatorname{pr}_J W),
 \qquad S(W)=\sum_{i=1}^k\binom{k}{i-1}\frac{u_i}{2^i}.
\]
We use ordinary coordinate projections and count a point with volume one in dimension zero. If $r$ coordinates occur in $W$, then
\[
                 1=u_0\le u_1\le\cdots\le u_r,\qquad u_i=0\quad(i>r).
\]
Indeed a maximizing projection of dimension $i<r$ lies in $W$ after the omitted coordinates are set to zero. Adjoin a unit vector in an unused active coordinate and take the pyramid.

Let $b(W)$ count the nonzero lattice points of $W$. For each support $J$, put a unit cube below every lattice point of that support in the corresponding coordinate space. The cubes have disjoint interiors and lie in the projection. Hence
\begin{equation}\label{eq:support}
 b(W)\le\sum_{i=1}^r\binom ri\frac{u_i}{i!}\le 4 S(W).
\end{equation}
For the last inequality use $r\le k$, so $\binom{r}{i-1}\le\binom{k}{i-1}$. It now suffices to use $2^i/i!\le2$ and
\[
 2\sum_{i=1}^r\binom ri\frac{u_i}{2^i}
 \ \le\ 4\sum_{i=1}^r\binom r{i-1}\frac{u_i}{2^i}.
\]
It suffices to test $u_i=\mathbf 1_{\{i\ge j\}}$ for $1\le j\le r$ by monotonicity. Half the difference of the right and left sides is then $\binom r{j-1}2^{1-j}-2^{-r}\ge0$.

Suppose that $Q\supset W+2\Delta_k$ is a polytope and put $R=k!\operatorname{vol}_k Q/2^k$. Our second estimate is
\begin{equation}\label{eq:mixR}
 R\ \ge\ \sum_{i=0}^k\binom ki\frac{u_i}{2^i}
 \ \ge\ 1+\frac{b(W)}2 .
\end{equation}
The last step follows again by the cube count. For the first, use multilinearity and monotonicity of mixed volumes, normalized by $V(Q[k])=\operatorname{vol}_k Q$, with brackets indicating repetition \cite[\S1.1]{VW}.

Indeed
\begin{equation}\label{eq:mix}
                  k!V(W[i],\Delta_k[k-i])\ge u_i .
\end{equation}
Replace $\Delta_k$ by its face in the coordinates complementary to a maximizing $J$, including the origin. The coefficient of $t^{k-i}$ in the volume of $W$ plus $t$ times this face is $\operatorname{vol}_i(\operatorname{pr}_J W)/(k-i)!$, by integration over the projection. In each nonempty fibre the leading volume is that of the face, and the fibres of $W$ are uniformly bounded. Comparing with the mixed volume expansion proves \eqref{eq:mix}. Lower-dimensional arguments are allowed by continuity. In dimension zero \eqref{eq:mixR} is immediate.

\paragraph{Organizing the monomials.}
Let $P_m$ be the part of $P$ in the first $m$ coordinates. Write
\[
 R_m=\frac{m!\operatorname{vol}_m P_m}{2^m},\qquad R_0=1,\qquad
 D_m=R_m-R_{m-1}.
\]
The pyramid on $P_{m-1}$ with vertex $2e_m$ gives $D_m\ge0$. Order the factors of a monomial in $A$ by increasing index and delete the last factor. The prefix still has degree at least two. Write its exponent uniquely as $w+h e_m$ with $h\ge1$ and $w$ supported in the first $k=m-1$ coordinates. At fixed $m,h$ let $B_h$ be the set of prefixes so recorded, represented by their $w$. Each prefix has at most $n$ possible last factors. We will show for each $m$ that
\begin{equation}\label{eq:charge}
                            \sum_h|B_h|\le4D_m .
\end{equation}

Assume some prefix occurs and let $H$ be the largest $h$ that occurs. By \eqref{eq:piv} the deleted factor can be moved to index $m$, and the resulting $h+1$ copies of that factor can be moved to earlier indices or dropped. The exponents of degree at most two are covered by $2\Delta_m$. Thus for each nonempty level,
\[
 W_h=\operatorname{conv}(\{0\}\cup B_h),\qquad
                  W_h+(h+1)\Delta_m\subset P_m .
\]
Here and below $W_h$ is placed at height zero. The inclusion for the translate at zero follows by deleting the factors of $w$. Deleting factors of $w$ preserves a prefix of degree at least two whenever a nonzero part of $w$ remains. Thus the same deletion rule makes $B_h\cup\{0\}$ closed under divisors, so $W_h$ is closed under coordinatewise decrease. In fact it contains the coordinate box below each generator, and convex combinations preserve this property.

\paragraph{The last level.}
Set $Q=P_k$, $W=W_H$. We have $Q\supset W+2\Delta_k$. Interpolate between $Q$ at height zero and $W$ at height $H+1$ inside $P_m$. Integrating the sections $(1-t)Q+tW$, $0\le t\le1$, gives
\[
 R_m\ge\frac{H+1}{2}\frac{k!}{2^k}
         \sum_{l=0}^k V(Q[k-l],W[l])
      \ge\frac{H+1}{2}\big(R_k+S(W)\big).
\]

For the first inequality the integral of $\binom kl(1-t)^{k-l}t^l$ is $1/(k+1)$. For the second keep the term $l=0$. In each remaining term replace $Q$ by $W+2\Delta_k$, expand and use \eqref{eq:mix}. The coefficient of $u_i/2^i$ in the resulting lower bound inside parentheses is
$\sum_{l=1}^i\binom{k-l}{i-l}=\binom k{i-1}$.
For $k=0$ this is just the length bound $R_1\ge(H+1)/2$. In particular
\[
             D_m\ge \frac{H-1}{2}R_k + \frac{H+1}{2}S(W).
\]

If $H=1$, zero is absent from $B_1$ because a prefix has degree at least two. Thus $|B_1|\le4S(W)\le4D_m$ by \eqref{eq:support}. For $H\ge2$ apply \eqref{eq:mixR} at each nonempty lower level. Level one contributes at most $2R_k-2$, and each intermediate level at most $2R_k-1$. These upper bounds also hold for empty levels since $R_k\ge1$. The last level contributes at most $1+4S(W)$. Adding gives
\[
 \sum_h|B_h|\le 2(H-1)R_k+4S(W)\le4D_m .
\]
This proves \eqref{eq:charge}. Summing over $m$ yields $|A|\le4n(R_n-1)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:vol}]
Apply Lemma~\ref{lem:convex} to the pivots in \eqref{eq:piv}. By \eqref{eq:vols},
\[
 \deg Z\ge 2^n\left(1+\frac{n(n+1)}{8n}\right).
\]
Now $n=s-2$. Equation~\eqref{eq:degree} transfers the bound to the width.
\end{proof}

\paragraph{Use of AI.} The author used AI in developing the arguments, checking the literature, testing examples and editing the exposition. The author takes responsibility for the mathematical claims and the final text.


\begin{thebibliography}{99}
\bibitem{BBK} P.~V.~Blagojevi\'c, B.~Bukh and R.~Karasev, Tur\'an numbers for $K_{s,t}$-free graphs: topological obstructions and algebraic constructions, \emph{Israel J. Math.} \textbf{197} (2013), 199--214. \printdoi{10.1007/s11856-012-0184-z}. \arx{1108.5254v3}.
\bibitem{BCLZ} P.~V.~M.~Blagojevi\'c, F.~R.~Cohen, W.~L\"uck and G.~M.~Ziegler, On complex highly regular embeddings and the extended Vassiliev conjecture, \emph{Int. Math. Res. Not. IMRN} (2016), 6151--6199. \printdoi{10.1093/imrn/rnv341}. \arx{1410.6052}.
\bibitem{BJJM} J.~Buczy\'nski, T.~Januszkiewicz, J.~Jelisiejew and M.~Micha\l ek, Constructions of $k$-regular maps using finite local schemes, \emph{J. Eur. Math. Soc.} \textbf{21} (2019), 1775--1808. \printdoi{10.4171/JEMS/873}. \arx{1511.05707}.
\bibitem{B15} B.~Bukh, Random algebraic construction of extremal graphs, \emph{Bull. Lond. Math. Soc.} \textbf{47} (2015), 939--945. \printdoi{10.1112/blms/bdv062}.
\bibitem{Bukh} B.~Bukh, Extremal graphs without exponentially small bicliques, \emph{Duke Math. J.} \textbf{173} (2024), 2039--2062. \printdoi{10.1215/00127094-2023-0043}. \arx{2107.04167}.
\bibitem{BJ1} B.~Bukh and Z.~Jiang, Bipartite algebraic graphs without quadrilaterals, first version (2015). \arx{1511.04719v1}.
\bibitem{BJ} B.~Bukh and Z.~Jiang, Bipartite algebraic graphs without quadrilaterals, \emph{Discrete Math.} \textbf{341} (2018), 1597--1604. \printdoi{10.1016/j.disc.2018.03.005}. Conjecture labels and preprint pages refer to \arx{1511.04719v2}.
\bibitem{CLYY} Q.~Chen, H.~Liu, Y.~Yang and K.~Ye, Random algebraic constructions for extremal and Ramsey problems, \arx{2510.07997v3} (2026).
\bibitem{Conlon} D.~Conlon, Some remarks on the Zarankiewicz problem, \emph{Math. Proc. Cambridge Philos. Soc.} \textbf{173} (2022), 155--161. \printdoi{10.1017/S0305004121000475}. \arx{2007.12816v3}.
\bibitem{EGHP} D.~Eisenbud, M.~Green, K.~Hulek and S.~Popescu, Small schemes and varieties of minimal degree, \emph{Amer. J. Math.} \textbf{128} (2006), 1363--1389. \printdoi{10.1353/ajm.2006.0043}. \arx{math/0404517}.
\bibitem{Fulton} W.~Fulton, \emph{Intersection Theory}, 2nd ed., Ergebnisse der Mathematik und ihrer Grenzgebiete (3), vol.~2, Springer, 1998. \printdoi{10.1007/978-1-4612-1700-8}.
\bibitem{Har} R.~Hartshorne, \emph{Algebraic Geometry}, Springer, 1977. \printdoi{10.1007/978-1-4757-3849-0}.
\bibitem{Grass} J.~Jelisiejew and H.~Keneshlou, On the construction of $k$-regular maps to Grassmannians via algebras of socle dimension two, \emph{Ann. Sc. Norm. Super. Pisa Cl. Sci.} (5) \textbf{25} (2024), 1763--1798. \printdoi{10.2422/2036-2145.202201_009}. \arx{2112.14106}.
\bibitem{Jiang} Z.~Jiang, \emph{Problems in Discrete Geometry and Extremal Combinatorics}, Ph.D. thesis, Carnegie Mellon University, 2016. \printdoi{10.1184/R1/6721154}.
\bibitem{KST} T.~K\H{o}v\'ari, V.~T.~S\'os and P.~Tur\'an, On a problem of K.~Zarankiewicz, \emph{Colloq. Math.} \textbf{3} (1954), 50--57. \printdoi{10.4064/cm-3-1-50-57}.
\bibitem{LR} G.~Lachaud and R.~Rolland, On the number of points of algebraic sets over finite fields, \emph{J. Pure Appl. Algebra} \textbf{219} (2015), 5117--5136. \printdoi{10.1016/j.jpaa.2015.05.008}. \arx{1405.3027}.
\bibitem{MS} M.~Musta\c{t}\u{a} and K.~Schwede, A Frobenius variant of Seshadri constants, \emph{Math. Ann.} \textbf{358} (2014), 861--878. \printdoi{10.1007/s00208-013-0976-4}. \arx{1203.1081}.
\bibitem{Q} B.~Quintero, Smaller exponential thresholds for Zarankiewicz, Tur\'an and multicolour Ramsey numbers, preprint (2026). \printdoi{10.5281/zenodo.25502630}.
\bibitem{Qdef} B.~Quintero, Zarankiewicz exponents for graphs definable over finite fields, preprint, version~2.1.0 (2026). \printdoi{10.5281/zenodo.25717021}.
\bibitem{Qbar} B.~Quintero, An exponential threshold for definable Zarankiewicz graphs, preprint, version~2.0.0 (2026). \printdoi{10.5281/zenodo.25789051}.
\bibitem{Schicho} J.~Schicho, The parametric degree of a rational surface, \emph{Math. Z.} \textbf{254} (2006), 185--198. \printdoi{10.1007/s00209-006-0941-y}. \arx{math/0506097}.
\bibitem{Shin} D.~Shin, The minimal degree of plane models of double covers of smooth curves, \emph{J. Pure Appl. Algebra} \textbf{214} (2010), 1001--1010. \printdoi{10.1016/j.jpaa.2009.09.006}. \arx{0809.1853}.
\bibitem{Stacks} The Stacks Project Authors, \emph{The Stacks Project}, \url{https://stacks.math.columbia.edu/}. Tags \href{https://stacks.math.columbia.edu/tag/0BYD}{0BYD}, \href{https://stacks.math.columbia.edu/tag/05K0}{05K0}, \href{https://stacks.math.columbia.edu/tag/0AB1}{0AB1}, \href{https://stacks.math.columbia.edu/tag/05F6}{05F6}, \href{https://stacks.math.columbia.edu/tag/05F9}{05F9}, \href{https://stacks.math.columbia.edu/tag/054K}{054K}, \href{https://stacks.math.columbia.edu/tag/0G4C}{0G4C}, \href{https://stacks.math.columbia.edu/tag/0578}{0578}.
\bibitem{Tseng} D.~Tseng, Collections of hypersurfaces containing a curve, \emph{Int. Math. Res. Not. IMRN} (2020), 3927--3977. \printdoi{10.1093/imrn/rny120}. \arx{1702.06517}.
\bibitem{VW} R.~van Handel and S.~Wang, On Minkowski's monotonicity problem, \arx{2507.20082} (2025).
\end{thebibliography}
\end{document}